\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[A linear range for maximum polygon hulls]{Maximum hulls of odd polygon animals\\ with at least $64n$ sides per cell}
\begin{abstract}
We determine the maximum convex hull area of $n$ edge-connected
regular $k$-gons and all maximizing animals for odd $k\ge64n$.
This replaces the earlier threshold $64n^{3/2}$ by a linear
one. The maximizers are strictly convex chains, determined by
at most two minimum cuts. A deletion estimate forces all
edges of a spanning tree onto one path. A short fan of
directions improves a relaxed score whenever a hull side
hides two or more steps. Finally a spectral estimate for
the signed area form, followed by individual angle variations,
controls every step on the scale of the angular mesh.
\end{abstract}
\maketitle

\section{The formula}
As in \cite[II.9]{K} take $n\ge3$ congruent regular $k$-gons
with disjoint interiors and connected graph of shared whole
sides. Write $M_k(n)$ for the maximum hull area divided by
cell area. Throughout $k$ is odd and $k\ge64n$. Take
apothem $1/2$ and write
\[
 s=n-1,\quad t=\pi/k,\quad r=(2\cos t)^{-1},\quad
 A=\tfrac k4\tan t,\quad \delta=r^2\sin t(1-\cos t).
\]
In particular $nt<1/20$. The formula is the one in
\cite{Many}, with smaller windows for large $n$.
Choose real angles $\theta_0=0,\dots,\theta_s$ satisfying
\[
 |\theta_i-i\pi/n|\le24t,\qquad
 \theta_i/t\in i+2\mathbb Z\quad (0\le i<s).
\]
For odd $n$ require $\theta_s/t\in1+2\mathbb Z$ and set
$b=2r$, $\sigma=0$. For even $n$ use
$\theta_s/t=j+1/2$, $j\in\mathbb Z$, $b=2r\cos(t/2)$,
$\sigma=(-1)^j$. Set
\[
 \begin{split}
 G&=\sum_{0\le i<j<s}\sin(\theta_j-\theta_i)
 + b\sum_{i<s}\sin(\theta_s-\theta_i)+\sigma\delta,\\
 C&=2r\cos(t/2)+(-1)^{(k-1)/2}\delta .
 \end{split}
\]

\begin{theorem}\label{main}
For odd $k\ge64n$,
\[
                   M_k(n)=1+\frac{sC+\max G}{2A}.
\]
All maximizing animals up to isometry are obtained by taking
unit steps in directions $\theta_0,\ldots,\theta_{s-1}$
from a cell with a side normal at zero, for lists attaining
the maximum. The last angle is auxiliary. The centre path
is strictly convex on closing by its chord. The optimization
takes at most two minimum cut problems with $O(n)$ vertices
and $O(n^2)$ arcs and algebraic capacities.
\end{theorem}
The result reduces the intermediate range of side counts in
the problem for odd polygons. We also discuss the uniqueness
argument of \cite{Turn} below.

\section{The signed relaxation}
For the hull of the centres let $J$ be twice its area plus
its perimeter, counting a segment twice. The twice area of
the cell hull lies between
\begin{equation}\label{disk}
       J+\pi/2\quad\text{and}\quad J+\pi/2+\eta,\qquad
       \eta=(1.02n+1.6)t^2.
\end{equation}
Indeed use disks of radii $1/2$ and $r$, and the outer
parallel body formula. Perimeter is at most $2s$ by a
doubled spanning tree, $2r-1\le0.51t^2$ and
$2\pi r^2-\pi/2\le1.6t^2$ for $t\le1/60$.

Consider the signed score
\[
 H=\sum_{0\le i<j<n}\sin(\theta_j-\theta_i),\qquad
 F_n=\tfrac n2\cot(\pi/(2n)).
\]
Let $H_*$ be its maximum with the physical grids as above
but no windows, no ordering, no anchor and a free last angle.
This maximum exists modulo $2\pi$. Rounding the regular list
on the physical grids gives $H_*\ge F_n-n^2t^2$ by Taylor's
formula. The gradient vanishes there before rounding by
cancellation of cosines. Each pair costs at most $2t^2$.

\begin{lemma}\label{near}
If such a list has $H\ge H_*-\eta$, common rotation and
choice of representatives give $\theta_0=0$ and offsets
$\theta_i-i\pi/n$ of diameter less than $22t$, with all
physical grids preserved.
\end{lemma}
\begin{proof}
Write $z_i=e^{\mathrm i\theta_i}$. The Hermitian matrix
with entries $-\mathrm i$ above the diagonal, $\mathrm i$
below and zero on it has quadratic form $2H$ at $z$.
For $a=(2j+1)\pi/n$, $0\le j<n$, the vector with entries
$e^{\mathrm i l a}$, $0\le l<n$, has eigenvalue
$\cot(a/2)$ by geometric summation. Thus $H\le F_n$.
Put $x=\pi/(2n)$ and $S=\cot x\ge0.57n$. The gap is
\[
 D=\cot x-\cot(3x)=2\cos x/\sin(3x)
                      \ge 2S/3\ge0.38n .
\]
With $w_l=e^{\mathrm i l\pi/n}$ choose $|\lambda|=1$ to
minimize $\|z-\lambda w\|$. Its square is at most twice
the squared distance to the complex span of $w$, by
$1-u\le1-u^2$ for $u=|\langle w,z\rangle|/n$. Therefore
\[
 \|z-\lambda w\|^2\le4(F_n-H)/D\le16nt^2,
\]
since $F_n-H\le1.52n^2t^2$.

Hold all but angle $i$ fixed. The varying part of $H$ is
the real scalar product of $z_i$ with entry $i$ of the
matrix times $z$. This entry is independent of $z_i$ and
within $4nt$ of $S\lambda w_i$ by Cauchy--Schwarz. Its
modulus $R$ is between $0.5n$ and $n$. Its direction differs
from that of $\lambda w_i$ by at most
$\arcsin(4nt/S)<7.1t$. A grid point within $t$ of this
direction costs at most $nt^2/2$ from the continuous best.
For the present angular distance $d\in[0,\pi]$ to the best,
\[
 R(1-\cos d)\le nt^2/2+\eta\le2.06nt^2.
\]
Thus $d<3t$ since $1-\cos(3t)>4.2t^2$.
All directions are within $11t$ of their rotated regular
ones. Subtracting the initial angle preserves the grids
because it is an even multiple of $t$.
\end{proof}

A maximizing list for $H_*$ now gives an actual chain.
Indeed any step list with offset diameter at most $22t$
has positive turns and span below $\pi$, so it closes
strictly convexly. After a common rotation all errors are
at most $11t$. A subchain of $l\ge2$ steps has displacement
of length at least
\[
 \frac{\sin(l\pi/(2n))}{\sin(\pi/(2n))}-11nt
              \ge\sqrt3-0.55>2r .
\]
Consecutive cells fit since the parity of the normals flips
at each step. The last free angle supplies the closing
length by maximization. Thus $J=s+H_*$ is attained, and
at any maximizing animal \eqref{disk} implies
\begin{equation}\label{budget}
 J\ge s+H_*-\eta,\qquad s+F_n-J\le3n^2t^2<0.008 .
\end{equation}

\section{Deleting a branch}
Take a spanning tree of centres at a maximum. It is plane
since each half edge runs inside its cell to the shared
midpoint. We recall the gap argument of \cite{Even,Many}.
The gaps are the directed sides of the centre hull in
positive order. Replace each by the tree path joining its
ends and let $g_i$ be the sum of its vectors. Then
\[
              J=\sum_{i<j}\det(g_i,g_j)+\sum_i|g_i|.
\]
Each edge separating extreme points occurs in two gaps with
opposite signs. Indeed either side of its cut has extremes
in a circular interval, by planar separation. Represent the
edge by a chord between these two gap indices. The chords
do not interlace by nesting of the tree cuts. Edges not
separating extremes do not occur.

We use the same expression for formal vectors obtained by
zeroing steps or changing their weights. At total integer
weight $l\ge1$ on the chords the expression is at most
$l+F_{l+1}$. To recall why, disjoint or coincident chords
have zero mixed determinant coefficient by cancellation
of opposite increments. The norm term is convex, so the
combined weight can be put on one of them without decrease.
Repeat to obtain a simple star or a triangle. For a triangle
the bound from \cite[Lemma 4]{Even} is
$l^2/(2\sqrt3)+\sqrt3 l$, more than $0.03$ below $l+F_{l+1}$
for $l\ge3$ as in \cite[Section 3]{Many}. In a star the
increments outside the common gap, read cyclically with
integer weights expanded, have total norm at most $l$.
Their sum gives the opposite of the common gap. Append
a unit direction giving its length as a determinant.
The resulting signed sum is at most $F_{l+1}$ by the
spectral bound. This argument applies after deletion
even though the remaining chords need not describe a tree.

By \eqref{budget} all $s$ edges occur and the concentration
process ends at a star. Let $d$ be its number of distinct
spokes. These $d$ chords were present originally.
We claim $s-d\le n/100$. Take the expanded directions and
the extra unit direction. Replacing determinants by absolute
values can only increase the score. On sorting the resulting
$n$ lines in $[0,\pi)$ with angles $\gamma_i$ put
$z_i=\gamma_i-i\pi/n$. The line estimate of
\cite[Lemma 2]{Many} gives
\[
     3n^2t^2\ge F_n-\sum_{i<j}\sin(\gamma_j-\gamma_i)
                  \ge \tfrac n6\sum_i(z_i-\bar z)^2 .
\]
In an equal run of length $m$ the squared deviations from
its own mean sum to $\pi^2 m(m^2-1)/(12n^2)$, at least
$\pi^2(m-1)/(2n^2)$. The total of $m-1$ is at least $s-d$.
Consequently $3n^2t^2\ge 3(s-d)/(4n)$ as claimed.

If any original chord misses the common gap, zero it.
In the determinant term it interacts with at most two
of the selected $d$ spokes and at most $s-d-1$ others.
Each interaction costs at most one, since two chords
sharing just one endpoint have mixed term a single signed
determinant, by reading the three nonzero gaps. The norm
loss is at most two. Hence
\[
                1+F_n-F_{n-1}-0.008\le s-d+3 .
\]
For $n<100$ there is no missing chord by integrality.
For $n\ge100$ this inequality is impossible by
$F_n\ge n^2/\pi-0.28$ and $F_{n-1}\le(n-1)^2/\pi$
(the lower bound follows from $x\cot x\ge1-0.34x^2$
for $0<x\le\pi/6$, or the estimate in \cite{Many}).
Thus every original chord meets the common gap.
Its tree path contains every edge, so the tree is a path.

\section{Opening a hidden group}
Read the path in the direction of the other gaps. Each
such gap is a group of consecutive steps, since the other
gaps together traverse each edge once in the reverse of
the common traversal. Choose the initial normal as zero.
The physical directions therefore belong to their respective
grids even for steps hidden behind a side. Append a unit
direction giving the length of the closing side as before.
Let $H_0$ be the signed sum with all within-group pairs
omitted. Then $J\le s+H_0$.

Suppose a group has size $m\ge2$. With the other directions
fixed its contribution is the sum of scalar products with
one vector of norm at most $n$. Write $\psi$ for that
vector's direction, arbitrary if zero. Replace the $m$ steps
by nearest allowed grid points to
\[
                 \psi+\frac{a_j}{n},\qquad
       a_j=j-(m-1)/2,\quad 0\le j<m .
\]
Include their internal pairs. The external loss is at most
\[
 \frac n2\sum_j(|a_j|/n+t)^2
 \le\frac1{2n}\left(1.1\,\frac{m(m^2-1)}{12}+0.0275m\right),
\]
by $(u+v)^2\le1.1u^2+11v^2$. For a pair at distance $l$
the new angle difference is between $0.9l/n$ and one
radian. Its sine is at least $0.75l/n$ since $\sin 1>0.84$.
The gain from included pairs is therefore at least
$0.75m(m^2-1)/(6n)$. The net gain exceeds $0.39/n$
for every $m\ge2$.

Repeat for every nonsingleton group, keeping the previously
included pairs. The final score is admissible for $H_*$
even if this intermediate construction has no geometric
realization. It follows that $J\le s+H_*-0.39/n$,
contrary to \eqref{budget} since $\eta<0.39/n$.
Thus all groups are singletons. In particular the true
list with a free closing direction satisfies Lemma~\ref{near}.

\section{Restoring cell area}
We verify the window changes in the area calculation of
\cite[Section 4]{Many}. For any physical list in the stated
windows the turns are at least $\pi/n-48t\ge\pi/(4n)$,
and the span is at most $(s-1)\pi/n+24t$. Nonconsecutive
centres have distance greater than $2r$. Indeed for $l\ge3$
the displacement is at least $2l/\pi-24lt>2r$ since
$n\ge l+1$ and $nt<1/20$. For $l=2$ use
$\sqrt3-48t$ when $n\ge4$, and for $n=3$ the first
step has zero error so $\sqrt3-24t$ suffices.
The total direction differs from $(s-1)\pi/(2n)$ by at
most $24t$, by projecting perpendicular to the two limiting
directions. The relevant angles stay in $[-\pi/2,\pi/2]$
since $48t<\pi/n$. Thus the turns at the closing side and
their supplements exceed $\pi/(4n)$, as do the supplements
at physical turns.

In an interval of radius $t$ around a side normal only
the two endpoint cells can support. Indeed the outside
neighbours lose at least $\sin(\pi/(4n)-t)>r-1/2$
in projection, and projections are monotone along both
chains from minimum to maximum. Elsewhere the best centre
beats its neighbours by at least $\sin t$. The transition
intervals are disjoint. Within each the translated support
difference is strictly increasing since $2r\sin t<\cos t$,
and the switch is within $t/4$ of the normal. Hence the
shoelace calculation in \cite[Section 4]{Many} gives
$2A$ plus twice the centre area and the bridge contributions.
Each ordinary bridge contributes $C$. The closing bridge
contributes the maximum of
\[
            b\sum_{i<s}\sin(\theta_s-\theta_i)+\sigma\delta .
\]
For clarity, the closing normal $\psi$ is the total step
direction plus $\pi/2$. For odd $n$ use its nearest allowed
vertex angle. For even $n$ use the midpoint of the mesh
interval containing the support switch. As in \cite{Many}
the difference of consecutive midpoint scores at a mesh
boundary equals $-2r\sin t$ times the translated support
difference there. Its defining formula is increasing
throughout the comparison interval since
$48t+2t<\pi/3$ and $2r\sin t<1/2$.
For an arbitrary window list the maximum over allowed
labels can only underestimate the actual contribution
if the best label lies outside the window. For the true
maximizer the normal differs from $s\pi/n$ by at most
$22t$ by Lemma~\ref{near}, and the best label is within
$t$ of it. Thus the maximum is attained inside.
This proves both directions of the formula.

Finally, after splitting by parity if necessary the pair
costs are Monge since each angle difference stays strictly
between zero and $\pi$ on the entire window rectangle.
There are constantly many labels per position. The threshold
construction in \cite[Section 5]{Many} gives the stated
cuts. This proves Theorem~\ref{main}.

\section{Uniqueness}
\begin{corollary}
The maximizing shape in Theorem~\ref{main} is unique up to
isometry if $n$ is odd, or if $n$ is even and
\[
             \varphi(2nk)/\varphi(2n)>28n .
\]
In particular $\varphi(k)>28n$ suffices in the even case.
\end{corollary}
\begin{proof}
For odd $n$ the simultaneous chord slope proof in
\cite[Section 6]{Many} applies directly. The required
angular comparisons stay in $(0,\pi)$ since
$48t<\pi/n$ and its candidate lists have offsets bounded
by two mesh units.

For even $n$ we give the changes to the rigidity and field
arguments in \cite[Sections 5, 8 and 9]{Many}. Use mesh
offsets $q_i=(\theta_i-i\pi/n)/t$. The min and max
comparisons, including translation by two, apply since
$50t<\pi/n$. Thus optimal lists form a chain with coordinate
ranges at most two. At a maximum all offsets have diameter
at most $23$. Indeed the physical steps give an actual
maximizer by Theorem~\ref{main}. The free closing direction
and the physical steps have diameter below $22$ in offset
units by Lemma~\ref{near}. Every maximizing auxiliary
angle is within one mesh unit of the free direction by
the transition rule, including ties.

In fact the diameter is below twelve. Decrease a largest
offset by two or increase a smallest by two, restoring the
anchor by translation. For diameter at least two both
moves are feasible. In the notation $W_{ij}=\sin(|i-j|\pi/n)$,
put $D_h=\sum_j W_{hj}(q_h-q_j)$ at the maximum index $h$
and $D_a=\sum_j W_{aj}(q_j-q_a)$ at the minimum index $a$.
On the segment from the regular list to these offsets,
the sine in each derivative comparison is at least
$(1-23u/64)W_{ij}$ at fraction $u$, by concavity.
Its average exceeds $0.82W_{ij}$. The regular unweighted
gradient is zero. Restoring the weight costs at most
$nt^2$ in the derivative and the pure second derivative
is bounded by $1.001n$. Taylor comparison of the two
moves yields
\[
 0.82\max(D_h,D_a)\le (1.001+t)n\le1.02n .
\]
The overlap $\sum_j\min(W_{hj},W_{aj})\ge0.24n$ for
$n\ge4$ even, by the row sums for $n\ge6$ and directly
for four. Thus $q_h-q_a\le2.04/(0.82\cdot0.24)<12$.

The cleared score difference now has degree at most $28n$
after monomial translation in $\exp(\mathrm i t/n)$ over
$\mathbb Q(\exp(\mathrm i\pi/n))$ as in \cite[Section 8]{Many}.
The assumed degree inequality gives an identity, hence common
correction parity and the exceptional identity in \cite{Turn}.
Reflection remains feasible since the diameter is below twelve.
For $2\varphi(g)>g$, $g=\gcd(n,k)$, Corollary 10 of
\cite{Many} now applies by its proof.

Otherwise $g\ge105$, $n\ge210$ and $t<0.000234$.
We record the numerical adjustments to the field lemma
of \cite[Section 9]{Many} so that the use of \cite{Turn}
does not depend on the old threshold. Put the extra label
first, use offsets $x$ relative to it with $x_0=0$,
$T=W/S$, and write $V$ for variance and
$E=x^t(I-T)x/n$. The same trial list of centred grid
representatives gives $V(x)\ge A_0$ and trial energy at most
$A_0+1/105+0.00283$ for the period variance lower bound
$A_0\le1/3$ in that lemma. These bounds involve only
the grid and the sine matrix. The Taylor error
$4tV/0.63+24t/S$ is now at most $0.0015V+0.000043$.
Consequently
\[
 0.9985E\le1.0015(A_0+1/105+0.00283)+0.000086,
 \qquad E-V<0.0144 .
\]
Thus $|(Tx)_i-m(x)|<0.12$ as before. The single move
error for $|h|\le2$ in units of $St^2$ is bounded by
$99|h|t/0.63+t/S<0.075$. This gives
$|(Tx)_0|\le0.575$ and $|x_i-(Tx)_i|\le1.0375$ at physical
indices. Hence $|m(x)|<0.695$, $|x_i-m(x)|<1.158$.
The moves and the trial remain within the new windows.

In the proof of \cite[Theorem 1]{Turn}, these bounds
still make each shift difference on a physical residue
zero or $\pm2$. On the advancing set the midpoint bounds
become $-0.853<z_i<0.158$. Thus all occupied midpoints
in one parity class still agree modulo two and have
magnitude below one, so agree exactly. The shift comparison
and two-moment contradiction there apply unchanged.
\end{proof}

The file \texttt{Item21LinearRange.lean} checks numerical
inequalities for repetition, deletion, opening a group,
the spectral and angle budgets and a finite distance sum.
The geometric, spectral and arithmetic arguments are written
proofs.

\end{document}